\documentclass[11pt,a4paper]{article}
\usepackage[width=147mm,height=238mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,fancyhdr,iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\usepackage{lmodern}\else
\usepackage{fontspec}\fi
\usepackage{hyperref}
\definecolor{navy}{HTML}{193D5A}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{A33B20}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=sea,
 pdftitle={How Often Does a Cell Move Change the Number of Part Sizes?},
 pdfauthor={Fedor B. Lyudogovskiy},bookmarksnumbered=true}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\br}[1]{\langle #1\rangle_q}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\oeid}[1]{\href{https://oeis.org/A#1}{A#1}}
\newcommand{\shc}{\operatorname{sinhc}}
\newcommand{\vect}[1]{\boldsymbol{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries How Often Does a Cell Move Change\\[3pt]
 the Number of Part Sizes?\par}
\vspace{12pt}
{\large Fedor B. Lyudogovskiy\par}
\vspace{2pt}
{\small\href{https://orcid.org/0000-0001-6405-8744}{ORCID 0000-0001-6405-8744}\par}
\end{center}
\begin{abstract}
In the partition graph of \(n\ge2\), two distinct partitions are adjacent if one can be obtained from the other by moving a single cell. Choose an undirected edge uniformly at random. The probability that the move changes the number of distinct part sizes tends to \(1/2\). It exceeds \(1/2\) for all \(n\ge16\) and decreases strictly from \(n=74\) onwards. Both thresholds are sharp. A joint limit law for the side lengths at marked corners explains why the absolute changes \(0,1,2\) occur in the limiting ratio \(9:8:1\). We give a bijection between edges with absolute change two and partitions of \(n\) with an ordered pair of distinct sizes, each occurring exactly twice. To establish the thresholds we compare consecutive coefficients on a common contour and check a finite range using exact integer arithmetic. At the last increase, from 73 to 74, the arcs at \(1\) and \(-1\) together predict a decrease. Including the primitive cube roots gives the correct sign.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 05A17. Secondary 11P82, 60C05.\\
\textit{Keywords.} Integer partitions, cell moves, doubletons, random corners, roots of unity.}

\section{Introduction and main results}\label{sec:intro}

Moving one cell in a Ferrers diagram can change the number of distinct part sizes by as much as two. How often does it change that number at all? If we choose an edge of the partition graph uniformly at random, the probability of a change is greater than one half for every \(n\ge16\). The excess tends to zero. Its last increase, from 73 to 74, is only
\begin{equation}\label{eq:tiny}
 \Pr_{74}(\text{change})-\Pr_{73}(\text{change})
 =\frac{822528632}{4094312003166355}
 \simeq 2.009\cdot10^{-7}.
\end{equation}
Two periods interact at this step. The contribution from \(-1\) almost cancels the decrease predicted by the arc at \(1\). Adding the primitive cube roots reverses the predicted sign.

Write \(\lambda\vdash n\) for a partition, \(m_i(\lambda)\) for the multiplicity of the positive part \(i\), and \(d(\lambda)=\#\{i\ge1:m_i(\lambda)>0\}\). The vertices of the partition graph are the partitions of \(n\). A cell move transfers a cell between two rows. The receiving row may be a new row of initial length zero. Delete any empty row and arrange the rows in non-increasing order. Equal parts are indistinguishable. We join distinct partitions related by a move and count each unordered edge once.

For an edge \(\{\lambda,\mu\}\) define the \emph{jump} by \(j=|d(\lambda)-d(\mu)|\). At most two sizes can disappear and at most two can be created, so \(j\in\{0,1,2\}\). Let \(J_j(n)\) count the edges with jump \(j\) and put \(E(n)=\sum_j J_j(n)\). For \(n\ge2\) set
\begin{equation}\label{eq:stats}
 \rho_j(n)=\frac{J_j(n)}{E(n)},\qquad
 U(n)=J_1(n)+4J_2(n),\qquad Q(n)=\frac{U(n)}{E(n)} .
\end{equation}
Under the uniform edge measure, \(1-\rho_0\) answers the question in the title and \(Q\) is the mean square of the jump. We use \(\Delta f(n)=f(n+1)-f(n)\).
\newpage
\begin{thm}[Sharp thresholds]\label{th:main}
For each statistic in Table~\ref{tab:main}, both strict inequalities hold from the indicated indices onwards. All eight thresholds are sharp. The only equality with a limit is \(\rho_0(7)=1/2\).
\end{thm}

\begin{table}[!ht]\centering
\caption{Limits and sharp thresholds. Each step is indexed by its left endpoint.}\label{tab:main}
\smallskip
\begin{tabular}{@{}cccc@{}}
\toprule
\(f\) & Limit \(\ell\) & \(f(n)-\ell\) & \(\Delta f(n)\)\\ \midrule
\(\rho_0\)& \(1/2\)& \(<0\) from \(16\)& \(>0\) from \(74\)\\
\(\rho_1\)& \(4/9\)& \(>0\) from \(6\)& \(<0\) from \(40\)\\
\(\rho_2\)& \(1/18\)& \(<0\) from \(13\)& \(>0\) from \(87\)\\
\(Q\)& \(2/3\)& \(<0\) from \(31\)& \(>0\) from \(123\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{cor}\label{cor:raw}
The inequalities \(J_0>J_1>J_2\) hold for all \(n\ge15\). The counts \(J_0,J_1,J_2\) increase strictly from \(n=6,5,13\), respectively. All four thresholds are sharp.
\end{cor}

Why is a jump of two so rare? Section~\ref{sec:edges} counts these edges by marking two sizes of multiplicity two in a partition of the \emph{same} area. This gives one of the generating functions in Section~\ref{sec:gf}. Section~\ref{sec:random} explains the limit \(1/18\) using two corners at area \(n+1\). Of 36 equally likely pairs of orderings in the limit, only two give a jump of two. Section~\ref{sec:thresholds} proves Theorem~\ref{th:main} and Corollary~\ref{cor:raw}. Section~\ref{sec:roots} returns to \eqref{eq:tiny} via roots of unity.

\paragraph{Previous work.}
The support of \(\lambda\) is its set of part sizes. Its cardinality \(d\) is denoted by \(\sigma\) in \cite{support,jumps}. All three counts were tabulated up to \(n=20\) in \cite[Section 7.2]{support}, with final triple \((1709,1650,186)\). The local tests in \cite[Theorem 3.4]{support} and \cite[Propositions 3.1 and 3.2]{jumps} describe how sizes appear and disappear. Gutschwager \cite[Lemma 3.6 and Remark 3.8]{gutsch} counted all edges together. In OEIS notation \cite{oeis}, \(E(n)=\text{\oeid{000097}}(n-2)\) for \(n\ge2\). We split this total by jump and determine the last exceptional steps of the resulting ratios.

\section{Edges and doubletons}\label{sec:edges}

In a left-aligned Ferrers diagram with longest row at the top, a cell is addable or removable if its insertion or deletion leaves a Ferrers diagram. For edges, the two types of cliques in \cite[Theorem 3.6]{clique} and \cite[Sections 3--5]{local} give the following description.

\begin{lem}\label{lem:corners}
Every edge comes uniquely from a pair of distinct addable cells of a diagram of area \(n-1\). It also comes uniquely from a pair of distinct removable cells of a diagram of area \(n+1\). Every such unordered pair gives an edge.
\end{lem}
\begin{proof}
For a move from a row of length \(p\) to one of length \(q\), shorten the last row of length \(p\) and extend the first of length \(q\), using a new row for \(q=0\). When \(p=q\) we need two copies and these rows are distinct. When \(p=q+1\) the move returns the original partition. In every remaining case the chosen rows preserve the order, even when \(p=q+2\) and the two final lengths coincide. The diagrams thus differ by one cell on each side. Their intersection and union are therefore the only possible lower and upper diagrams. Conversely, two distinct addable cells are incomparable in the coordinate order, as are two distinct removable cells. The two choices give distinct diagrams related by a move. Their intersection or union recovers the original diagram.
\end{proof}

Set \(m_0=\infty\). For the lower diagram, extending a row of length \(i\) (possibly zero) changes \(d\) by \(\one_{m_{i+1}=0}-\one_{m_i=1}\). For the upper diagram, removal at an occupied positive size \(i\) changes \(d\) by
\begin{equation}\label{eq:sign}
 s_i=\one_{m_i\ge2}-\one_{m_{i-1}>0}.
\end{equation}
Indeed, the size \(i\) survives precisely when its multiplicity is at least two, and \(i-1\) is created precisely when it is positive and absent. In either construction the jump is the absolute difference of the two signs evaluated on the common diagram.

\paragraph{Which experiment?}
Choose uniformly among diagrams of area \(n+1\) marked with an ordered pair of distinct removable cells. Forgetting the order gives a uniform edge, since each edge occurs twice. The weight of the upper diagram is \(d(d-1)\). A uniform vertex of area \(n\) followed by a uniform neighbour instead gives each directed edge from \(\lambda\) weight \(1/(p(n)\deg\lambda)\), where \(p(n)\) is the partition number. One can also choose uniformly over all directed transfers between labelled rows in all partitions, with one possible new row and loops excluded.

At \(n=4\) the only edge preserving \(d\) joins \((3,1)\) to \((2,1,1)\), both of degree three. There are five edges and five vertices. In descending lexicographic order the numbers of allowed labelled moves are \(1,3,4,5,12\). Indeed, for an existing target the number of choices is \(m_p(m_q-\one_{p=q})\), and for a new one it is \(m_p\), excluding \(p=q+1\) throughout. The preserving edge arises from one labelled move from \((3,1)\) and two from \((2,1,1)\). Thus the three preservation probabilities are respectively \(1/5\), \(2/15\) and \(3/25\).

\subsection{Two successive moves}

Orient every edge upwards, so that the transferred cell moves to a higher row. The two differing cells determine the rows and orientation uniquely. Transposition preserves \(d\), since the distinct column heights are the cumulative multiplicities of the different row lengths. It reverses the vertical order of the two incomparable cells. Reorienting upwards turns a gain of \(j\) into a loss of \(j\), pairing distinct edges for \(j>0\).

Call a size occurring exactly twice a \emph{doubleton}, and let \(D_2(\pi)\) count doubletons in \(\pi\).
\begin{thm}[Ordered doubletons]\label{th:double}
There is a bijection between edges with jump two and partitions of \(n\) with an ordered pair of distinct doubletons. Hence
\begin{equation}\label{eq:double}
 J_2(n)=\sum_{\pi\vdash n}D_2(\pi)\bigl(D_2(\pi)-1\bigr).
\end{equation}
For either ordering of the marks \(a>b\), the smaller of the two values of \(d\) is
\begin{equation}\label{eq:layer}
 h(\pi;a,b)=d(\pi)-2+\one_{m_{a+1}(\pi)=0}
                 +\one_{b>1,\,m_{b-1}(\pi)=0}.
\end{equation}
\end{thm}
\begin{proof}
Replace \(a,b\) by \(a+1,b-1\) twice in succession, omitting a zero part. The first move leaves one copy of each marked size and supplies every required positive outside size. The second removes the last copies of \(a,b\) and creates no size. For the order \((a,b)\) take the second edge. For \((b,a)\) take its transpose. The signed changes in \(d\) on the upward moves are \(-2\) and \(+2\), so the edges are distinct even when \(\pi\) is self-conjugate. Counting the surviving sizes after the second move gives \eqref{eq:layer}.

To invert the construction, first transpose the edge if the upward move increases \(d\). In an upward move \(a,b\mapsto a+1,b-1\) we have \(a\ge b>0\). If \(a=b\), at most one size can disappear. A loss of two forces \(a>b\), both original sizes to be singletons, and every positive member of \(\{a+1,b-1\}\) to be present already.

In the source partition, replace one \(a+1\) by \(a\). Replace one \(b-1\) by \(b\) if \(b>1\), or insert a part 1 if \(b=1\). This recovers exactly two copies of each mark. The four lengths, counting zero if needed, are distinct even if \(a=b+1\), and there is no choice among equal copies. The initial transposition records which order to restore. Figure~\ref{fig:double} illustrates both boundary cases at once.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=4.4mm,y=-4.4mm,draw=navy,line width=.48pt]
\foreach \x/\y in {0/0,1/0,0/1,1/1,0/2,0/3,8/0,9/0,10/0,8/1,9/1,8/2,16/0,17/0,18/0,16/1,17/1,18/1}
 \draw[fill=navy!5] (\x,\y) rectangle ++(1,1);
\foreach \x/\y in {0/3,8/2}
 {\draw[fill=rust!14] (\x,\y) rectangle ++(1,1);
  \fill[rust] (\x+.5,\y+.5) circle (1.7pt);}
\foreach \x/\y in {10/0,18/1}
 {\draw[fill=sea!18] (\x,\y) rectangle ++(1,1);
  \draw[sea,thick] (\x+.23,\y+.5)--++(.54,0) (\x+.5,\y+.23)--++(0,.54);}
\draw[->,thick,navy] (2.9,1.43)--(7.1,1.43) node[midway,above] {\small \(+1\)};
\draw[->,thick,navy] (11.8,1.43)--(15.3,1.43) node[midway,above] {\small \(-2\)};
\foreach \x/\v in {1/{2,2,1,1},9.5/{3,2,1},17.5/{3,3}}
 \node at (\x,4.9) {\small \((\v)\)};
\end{tikzpicture}
\caption{At \(n=6\) each move transfers a cell from a row of length 1 to a row of length 2. A dot marks the cell to be moved and a plus its position after the move. The arrow labels give the changes in \(d\). Only the second edge is counted for the order \((2,1)\).}\label{fig:double}
\end{figure}

\subsection{The end of each row}

Let \(T(n,k)\) count partitions with \(k\) doubletons and put \(P(q)=\prod_{i\ge1}(1-q^i)^{-1}\). Deutsch tabulated \(T(n,k)\) in \oeid{116644} \cite{oeis}. The case \(m=2\) of the multiplicity formula of Corteel, Pittel, Savage and Wilf \cite[Theorem 1, (9)]{cpsw} gives
\begin{equation}\label{eq:triangle}
 \sum_{n,k\ge0}T(n,k)y^kq^n
 =P(q)\prod_{i\ge1}\bigl(1+(y-1)q^{2i}(1-q^i)\bigr).
\end{equation}
{\spaceskip=\fontdimen2\font plus .24em minus \fontdimen4\font\binoppenalty=10000\hyphenpenalty=10000
This changes just the weight of multiplicity two at each size. The first moment \(\sum_k kT(n,k)\) is \oeid{116646}\((n)\). Theorem~\ref{th:double} identifies the second factorial moment \(\sum_k k(k-1)T(n,k)\) as an edge count.\par}

\begin{cor}\label{cor:rows}
The positive entries of row \(n\) occupy exactly columns \(0\) through
\begin{equation}\label{eq:row}
 k_{\max}(n)=
 \begin{cases}
 \lfloor(\sqrt{4n+1}-1)/2\rfloor,& n\ \text{even},\\
 \lfloor\sqrt n\rfloor-1,& n\ \text{odd}.
 \end{cases}
\end{equation}
In particular \(J_2(n)>0\) exactly for \(n=6\) and \(n\ge8\).
\end{cor}
\begin{proof}
Column zero counts \((n)\) for \(n>0\) and the empty partition for \(n=0\). For \(k\ge1\) the smallest possible area is \(k(k+1)\), from doubling \(1,\ldots,k\). Absorb any even excess by increasing both largest parts equally. For odd \(n\) there must be a part \(h\) outside the doubled sizes. If \(h\le k\), the least expensive doubletons avoid \(h\) by using \(k+1\) in its place. The excess is at least \(2(k+1-h)+h\ge k+1\). If \(h>k\), its cost alone suffices. Conversely, append any odd excess of at least \(k+1\) as a single part. The odd criterion is therefore \(n\ge(k+1)^2\). Taking \(k=2\) gives the support of \(J_2\).
\end{proof}

Thus row \(n\) of \oeid{116644} has exactly \(1+k_{\max}(n)\) entries. Corollary~\ref{cor:rows} settles the question of first occurrence in \cite[Problem 7.2]{jumps}. As for the location of these edges, Theorem~\ref{th:double} parametrises them and \eqref{eq:layer} gives the smaller of the two support sizes.

\section{Generating functions and the mean square}\label{sec:gf}

It suffices to find the total number of edges, the number with jump two and the sum of the squared jumps. The other counts then follow by subtraction. Write \(F_i=1-q^i\), \(L_i=q^i/F_i\) and define the rational factors below by
\begin{equation}\label{eq:kernels}
 PR_E=\sum_{n\ge0}E(n)q^n,\qquad
 PR_j=\sum_{n\ge0}J_j(n)q^n,\qquad PR_Q=\sum_{n\ge0}U(n)q^n .
\end{equation}
All the counts in \eqref{eq:kernels} vanish for \(n<2\). Thus \(Q(n)\) is the ratio of the coefficients of \(q^n\) in \(PR_Q\) and \(PR_E\).

\begin{prop}\label{pr:rat}
The factors in \eqref{eq:kernels} are given by
\begin{equation}\label{eq:rational}
\begin{aligned}
 R_E&=\frac{q^2}{F_1F_2},&
 R_2&=(L_2-L_3)^2-L_4+2L_5-L_6,\\
 R_Q&=\frac{2q^3(1+2q-q^2+2q^3)}{F_2 F_4(1+q+q^2)},&
 R_1&=R_Q-4R_2,\quad R_0=R_E-R_Q+3R_2 .
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
For \(0<q<1\) give a partition \(\nu\) weight \(q^{|\nu|}/P(q)\), and write \(\br{\cdot}\) for expectation. The product for \(P\) makes the multiplicities independent, with \(\Pr(m_i\ge a)=q^{ia}\). All sums of local indicators below have finite second moments, since the total is bounded by a constant times \(|\nu|\) and the series for \(P\) converges locally in the unit disc.

Two different removable cells correspond to two occupied sizes. Lemma~\ref{lem:corners} therefore gives
\[
 qR_E=\left\langle\binom d2\right\rangle_q
      =\sum_{1\le i<j}q^{i+j}=(L_1^2-L_2)/2.
\]
The factor \(q\) accounts for the upper diagram's extra cell. This gives Gutschwager's formula. For a doubleton the probability at size \(i\) is \(q^{2i}(1-q^i)\). By independence and \eqref{eq:double}, \(R_2\) is the square of the sum of these probabilities less the sum of their squares. There is no shift in area.

\smallskip\noindent\emph{The local calculation for \(R_Q\).}
Let \(I_i=\one_{m_i>0}\), \(I_0=1\), and extend \eqref{eq:sign} by zero at absent sizes, so \(s_i=\one_{m_i\ge2}-I_i I_{i-1}\) for all \(i\ge1\). On summing squared differences over unordered pairs we obtain
\begin{equation}\label{eq:energy}
 qR_Q=\left\langle d\sum_i s_i^2-\left(\sum_i s_i\right)^2\right\rangle_q
      =\sum_{i<j}\br{I_i s_j^2+I_j s_i^2-2s_i s_j}.
\end{equation}
At \(x=q^i\), with \(u=q^{-1}\), we have
\[
 \br{I_i}=x,\qquad g_i=\br{s_i}=(1-u)x^2,\qquad
 v_i=\br{s_i^2}=(1+u)x^2-2ux^3 .
\]
Indeed \(I_{i-1}\) has mean \(ux\), also for \(i=1\), and a repeated size forces \(I_i=1\). Denote the sums over \(i\) of these three means by \(M_0,G_0,T_0\), respectively.

Replacing the means of products by products of means in \eqref{eq:energy} gives \(M_0 T_0-G_0^2-V\), where \(V=\sum_i(q^iv_i-g_i^2)\) removes the diagonal. Explicitly,
\begin{equation}\label{eq:local}
\begin{aligned}
 M_0&=L_1,& G_0&=(1-u)L_2,\\
 T_0&=(1+u)L_2-2uL_3,& V&=(1+u)L_3-(1+u^2)L_4 .
\end{aligned}
\end{equation}

Only adjacent sizes involve a common multiplicity. For \(j=i+1\), the expectation of \(I_j s_i^2\) still factors.

Each of the other products vanishes unless \(i\) is occupied. Given this event, \(s_j=-\one_{m_j=1}\) is independent of the tests at \(i\) and \(i-1\). Its first two moments are \(-qx(1-qx)\) and \(qx(1-qx)\). The correction at this pair is
\[
\begin{aligned}
 &x\{qx(1-qx)-v_j\}-2g_i\{-qx(1-qx)-g_j\}\\
 &\hspace{22mm}=qx^2(1-x)\{1+2(1-q-u)x\}.
\end{aligned}
\]
Summing the correction yields
\begin{equation}\label{eq:star}
 \begin{aligned}
 W_*&=q\{L_2-L_3+2(1-q-u)(L_3-L_4)\},\\
 qR_Q&=M_0T_0-G_0^2-V+W_* .
 \end{aligned}
\end{equation}
Substitution gives the stated \(R_Q\). The two remaining identities follow from \eqref{eq:stats}. Equality on \(0<q<1\) proves the series identities.
\end{proof}

If \(\mathcal H_k\) counts hooks of length \(k\), then \(\mathcal H_1=d\) and in \eqref{eq:energy} we have \(\sum_i s_i=\mathcal H_2-\mathcal H_1\). A vertical hook of length two occurs once per repeated size and a horizontal one once per occupied \(i\ge2\) with \(m_{i-1}=0\). For mixed moments see Anible and Keith \cite[Theorem 7 and Corollary 1]{ak}. For \(A_i=\one_{m_i\ge2}\), \(s_i^2=I_i-A_i+(2A_i-I_i)(1-I_{i-1})\). Thus the sums of \(I_i,s_i,s_i^2\) use only thresholds and gaps as in \cite[Appendix A, Lemma 21, (48)--(49)]{mixed}. Gap terms start at \(i=2\).

\subsection{Two consequences of the calculation}

First, for exact coefficient extraction put \(D=F_3F_4F_5F_6/F_1^2\) and \(N_j=DR_j\), with \(N_Q=N_1+4N_2\). Clearing denominators in \eqref{eq:rational} gives
\begin{equation}\label{eq:numer}
\begin{aligned}
 N_0={}&q^2(1+q+q^2+6q^3+10q^4+15q^5+12q^6+12q^7\\
       &\hspace{15mm}{}+11q^8+8q^9+8q^{10}+5q^{11}-q^{12}+q^{13}),\\
 N_1={}&2q^3(1+q)(1+2q+q^2+2q^3+q^4+5q^5\\
       &\hspace{33mm}{}+2q^6+3q^7+2q^8-q^9+2q^{10}),\\
 N_2={}&2q^6(1+q+q^2+q^4+q^6).
\end{aligned}
\end{equation}

Second, the mean square singles out a cancellation that will reappear at the cube roots of unity. Write \(\Phi=1+q+q^2\). From \eqref{eq:local}--\eqref{eq:star},
\begin{equation}\label{eq:cancel}
\begin{aligned}
 q(R_Q-2R_E/3)&=M_0(T_0-M_0/3)-G_0^2-(V-L_2/3)+W_*,\\
 T_0-M_0/3&=\frac{2q(1-q)}{3\Phi},\qquad G_0=-\frac q{1+q},\\
 V-L_2/3&=\frac{q^2(q-1)}{3(1+q)\Phi},\qquad
 W_*=\frac{q^3(q-1)}{(1+q)(1+q^2)\Phi}.
\end{aligned}
\end{equation}
As \(q\to1\), the first line tends to \(2/9-1/4=-1/36\). At either primitive cube root each term has at most a simple pole. Consequently \(R_Q/R_E-2/3\) has a double zero at \(q=1\), and \(R_Q\) has no double pole at the cube roots. In the decomposition
\begin{equation}\label{eq:vector}
 (R_0,R_1,R_2)=(1,0,0)R_E+(-1,1,0)R_Q+(3,-4,1)R_2
\end{equation}
only the last term can produce either a linear correction after division by \(R_E\) near \(q=1\) or a double pole at a primitive cube root.

\section{A random pair of corners}\label{sec:random}

The limits in Table~\ref{tab:main} have a probabilistic explanation independent of the rational simplifications. At the removable corner of a block of rows of length \(i\), consider the two sides of the boundary meeting at that corner. Its vertical side has length \(M_i=m_i\) and its horizontal side has length
\[
 B_i=i-\max\bigl(\{j<i:m_j>0,\ j\ge1\}\cup\{0\}\bigr).
\]
In this notation \(s_i=\one_{M_i\ge2}-\one_{B_i=1}\). The two tests become independent conditional on the limiting position.

Put \(C=\pi^2/6\), \(N=n+1\) and \(\delta=\sqrt{C/N}\). From all upper diagrams of area \(N\) with an ordered list of \(r\) distinct removable corners, choose one marked object uniformly. The marginal weight of a diagram is the falling factorial \((d)_r=d(d-1)\cdots(d-r+1)\).

\begin{thm}[Marked corners]\label{th:marks}
As \(N\to\infty\) with \(r\ge1\) fixed, the \(r\) triples \((\e^{-\delta i},M_i,B_i)\) at the marked corners converge jointly to independent copies of \((X,M,L)\), where \(X\) is uniform on \((0,1)\) and
\begin{equation}\label{eq:law}
 \Pr(M\ge a,L\ge b\mid X=x)=x^{a-1}(1-x)^{b-1}
 \qquad(a,b\in\mathbb Z_{\ge1}).
\end{equation}
\end{thm}
\begin{proof}
Fix distinct marked sizes \(i_1,\ldots,i_r\). Removing one part of each marked size leaves \(p(N-S)\) completions, where \(S=\sum_j i_j\) and \(p(m)=0\) for \(m<0\). The Hardy--Ramanujan formula \(p(N)\sim\e^{2\sqrt{CN}}/(4\sqrt3 N)\) \cite[(27.14.8)]{dlmf} yields, for fixed \(A\),
\begin{equation}\label{eq:ratio}
 \frac{p(N-S)}{p(N)}=
 \e^{-\delta S}(1+o(1))\quad(0\le S\le A\sqrt N),\qquad
 \frac{p(N-S)}{p(N)}\ll\e^{-\delta S/3}\quad(S\ge0).
\end{equation}
The first estimate is uniform because \(N-S\) tends uniformly to infinity and the error in the exponent is \(O(S^2/N^{3/2})\). For \(S\le N/2\) use concavity of the square root and \(N/(N-S)\le2\). For \(N/2<S\le N\) bound the numerator by \(p(\lfloor N/2\rfloor)\), using \(2(1-1/\sqrt2)>1/3\).

Write \(u_j=\delta i_j\). The sum of the ratios over tuples with \(\max u_j>A\) is \(O_r(\delta^{-r}\e^{-A/3})\) by geometric summation. Fix thresholds \(a_j,b_j\) and put \(B=\max b_j\). Discard tuples with an index at most \(B\) or two indices at distance at most \(B\). Each restriction fixes one index up to \(O(B)\) choices once the others are known. The discarded mass is \(O_{r,B}(\delta^{1-r})\), also allowing repeated indices in the dominating sum. Hence, in units of \(p(N)\) the total number of marked objects is asymptotic to
\(\delta^{-r}\int_{(0,\infty)^r}\prod_j\e^{-u_j}\dd u_j=\delta^{-r}\).
This follows first on compact boxes by Riemann summation and then by the tail bound. All estimates remain valid with a bounded continuous test function of the positions, up to its supremum norm.

For the surviving tuples the tests involve disjoint positive sites. Require at least \(a_j\) parts of size \(i_j\) and exclude parts of sizes \(i_j-v\) for \(1\le v<b_j\). By inclusion--exclusion, each subset \(T\) of the excluded sites contributes with sign \((-1)^{|T|}\) and with \(S\) in \eqref{eq:ratio} replaced by
\[
 S'=\sum_j a_j i_j+\sum_{(j,v)\in T}(i_j-v).
\]
In each term \(S'\ge S\), so the same tail bound applies up to a fixed factor. On compact boxes the offsets contribute \(\e^{\delta v}\to1\). After division by the total mass the resulting density for these joint tail events tends, in the Riemann sums, to
\[
 \prod_{j=1}^r \e^{-u_j}\e^{-(a_j-1)u_j}(1-\e^{-u_j})^{b_j-1}.
\]
Now \(x_j=\e^{-u_j}\) takes the base measure to Lebesgue measure on the unit cube. Testing against continuous functions gives \eqref{eq:law} and the product structure. Differences of tails give point probabilities. For each fixed \(H\), either length has limiting tail probability \(1/H\) at \(H\). Thus \(\limsup_{N\to\infty}\Pr(\max_{j\le r}\{M_{i_j},B_{i_j}\}\ge H)\le 2r/H\) by the union bound. Letting \(H\to\infty\) now gives tightness in the discrete coordinates.
\end{proof}

\paragraph{One mark and several marks.}
For a uniform upper diagram the preceding count gives \(\E[(d)_s]\sim\delta^{-s}\) for each fixed \(s\). The cases \(s=1,2\) imply \(\delta d\to1\) in mean square. Since \(d(d+1)\le2N\), the density \((d)_r/\E[(d)_r]\) tends to one in \(L^1\). Compare the uniform marked object with a uniform upper diagram conditioned on \(d\ge r\), followed by a uniform list. Given the diagram, the two lists have the same law. The total variation distance between the resulting laws on marked diagrams is thus at most
\[
 \tfrac12\E\left|\frac{(d)_r}{\E[(d)_r]}-1\right|+\Pr(d<r)=o(1).
\]
Here the expectation and probability refer to an unconditioned uniform upper diagram.

For one mark, integrating \eqref{eq:law} gives \((a-1)!(b-1)!/(a+b-1)!\). This is the ratio of the leading constants for types \((a^+,b^+)\) and \((1^+,1^+)\) in Blecher, Brennan, Knopfmacher and Mansour \cite[Theorem 7.4]{bbkm}. The plus signs specify lower bounds. For exact lengths we obtain \(a!b!/(a+b+1)!\) by taking differences in both coordinates, in agreement with \cite[Theorem 7.2]{bbkm}. The marginal \(\Pr(M=m)=1/(m(m+1))\) agrees with \cite[Theorem~3]{cpsw}. The joint density \(\e^{-my}(1-\e^{-y})\) at \(-\log X=y,\ M=m\) agrees with Mutafchiev \cite[Procedure 2 and Theorem 2]{mut}. Here the joint law also retains the gap below each of several distinct marked sizes.

\begin{cor}\label{cor:orders}
The limiting frequencies of jumps \(0,1,2\) are in the ratio \(9:8:1\).
\end{cor}
\begin{proof}
Given \(X=x\), the events \(M\ge2\) and \(L=1\) are independent and both have probability \(x\). The limiting sign is therefore distributed as
\begin{equation}\label{eq:orders}
 \one_{Y<X}-\one_{Z<X}
\end{equation}
for three independent uniform variables \(X,Y,Z\) on \((0,1)\). Exactly one of their six orders gives \(+1\), one gives \(-1\), and four give zero. For \(r=2\), Lemma~\ref{lem:corners} and Theorem~\ref{th:marks} give 36 equally likely pairs of orders. Equal signs account for \(1+1+16=18\), a difference of one for 16, and opposite nonzero signs for 2. Thus the limits are \(1/2,4/9,1/18\), with mean square \(2/3\).
\end{proof}

\section{Sharp thresholds}\label{sec:thresholds}

Taking a first difference reduces the leading correction to each limit by two powers of the saddle parameter. To control its sign we use a single contour for two consecutive coefficients. The numerator of the difference of ratios is then a determinant. Symmetrising its integral reveals the sign and gives an explicit bound for all \(n\ge102809\).
\newpage
\subsection{A common contour}

Use \(j=0,1,2,Q\) in this order, with \(\rho_Q=Q\). Set
\begin{equation}\label{eq:params}
 t=\sqrt{\frac C{n-1/24}},\qquad h=\sqrt{t/C},\qquad
 K=\frac{\e^{2C/t}}{4\pi\sqrt{2C}},\qquad H_j(z)=\frac{R_j(\e^{-z})}{R_E(\e^{-z})}.
\end{equation}
The vectors used to centre and rescale \(H_j\) are
\begin{equation}\label{eq:leads}
 \ell=(1/2,4/9,1/18,2/3),\quad
 a=(-1/60,1/45,-1/180,-1/18),\quad k=(1,1,1,2).
\end{equation}
Define analytic functions near zero by
\begin{equation}\label{eq:FG}
 F(z)=2z^2 R_E(\e^{-z}),\qquad
 G_j(z)=\frac{H_j(z)-\ell_j}{a_j}=z^{k_j}b_j(z).
\end{equation}
By \eqref{eq:rational}, \(F(0)=b_j(0)=1\). The double zero of \(H_Q-2/3\) reflects~\eqref{eq:cancel}.

\begin{lem}[Consecutive coefficients]\label{lem:contour}
Suppose \(t\le1/250\) and \(m=0,1\). Use either \((R,G)=(R_E,1)\) or \((R,G)=((R_j-\ell_jR_E)/a_j,G_j)\). With \(z=t\e^{\ii\theta}\) and
\[
 \dd\omega(\theta)=\frac{\exp(2(\cos\theta-1)/h^2)}{h\sqrt\pi}\dd\theta
\]
we have
\begin{equation}\label{eq:integral}
 \frac{[q^{n+m}]PR}{K}
 =I_m(G)+\varepsilon_m,\qquad
 I_m(G)=\int_{-\pi/6}^{\pi/6}\e^{-\ii\theta/2}F(z)G(z)\e^{mz}\dd\omega(\theta),
\end{equation}
where \(\abs{\varepsilon_m}\le10^9t^{-6}\e^{-0.43/t}<t^7\). On \(|z|\le0.006\) we have \(|F'(z)|\le1\) and \(|b'_j(z)|\le15\).
\end{lem}

Appendix~\ref{app:explicit} gives the bounds and the contour deformation. In particular the same \(t,h,K\) apply for both values of \(m\).

\begin{prop}[Smooth terms]\label{pr:smooth}
All four ratios admit asymptotic expansions to any fixed order. They begin with
\begin{equation}\label{eq:smooth}
\begin{aligned}
 \rho_0&=\tfrac12-\tfrac1{60}t-\tfrac{19}{180}t^2+O(t^3),&
 \rho_1&=\tfrac49+\tfrac1{45}t+\tfrac{43}{270}t^2+O(t^3),\\
 \rho_2&=\tfrac1{18}-\tfrac1{180}t-\tfrac{29}{540}t^2+O(t^3),&
 Q&=\tfrac23-\tfrac1{18}t^2+O(t^3).
\end{aligned}
\end{equation}
Up to scale and addition of a constant, \(Q\) is the only nonconstant linear combination of the three jump probabilities whose linear correction vanishes.
\end{prop}
\begin{proof}
For the uncentred coefficients apply Lemma~\ref{lem:contour} by linearity, with \(m=0\). The inequality \(2(1-\cos\theta)\ge4\theta^2/\pi^2\) bounds the mass of the arc by \(\pi/2\). Hence truncating the Taylor series of \(F\) or \(FH_j\) at degree \(M\) gives an error of \(O_M(t^{M+1})\). The error in the lemma is exponentially small. Put \(hy=2\sin(\theta/2)\). By symmetry a monomial \(z^r\) contributes \(t^r\) times the integral against \(\e^{-y^2}\dd y/\sqrt\pi\) of
\[
 P_r(hy)=\frac{\cos((r-1/2)\theta)}{\cos(\theta/2)},\qquad
 P_0=P_1=1,\quad P_{r+1}(x)=(2-x^2)P_r(x)-P_{r-1}(x).
\]
Extending the integral to the real line introduces only an exponentially small error for each fixed polynomial.

Applying Pascal's identity twice in the recurrence gives \([x^{2s}]P_r=(-1)^s\binom{r+s-1}{2s}\) by induction for \(r\ge1,\ 0\le s<r\), with no other terms. The Gaussian moment of order \(2s\) is \((2s)!/(4^s s!)\), so the resulting linear map is
\begin{equation}\label{eq:transfer}
 \mathcal L(1)=1,\qquad
 \mathcal L(z^r)=t^r\sum_{s=0}^{r-1}
 \frac{(r+s-1)!}{s!(r-s-1)!}\left(-\frac{t}{4C}\right)^s\quad(r\ge1).
\end{equation}
Divide \(\mathcal L(FH_j)\) by \(\mathcal L(F)=1+O(t)\) as formal series. Through degree two the map agrees with substitution \(z=t\), giving \eqref{eq:smooth} directly from \eqref{eq:rational}. The vector of linear coefficients for the three probabilities is \((-3,4,-1)/180\). Its orthogonal plane is spanned by \((1,1,1)\) and \((0,1,4)\).
\end{proof}

Since \(t(n+1)-t(n)=-t^3/(2C)+O(t^5)\), expansion through degree \(k_j+2\) gives
\begin{equation}\label{eq:drift}
 \Delta\rho_j=-\frac{k_ja_j}{2C}t^{k_j+2}+O(t^{k_j+3}).
\end{equation}
To obtain a numerical threshold we now bound the step directly.

\subsection{A determinant with a fixed sign}

\begin{lem}\label{lem:sign}
For every \(n\ge102809\) each of the four ratios \((\rho_j(n)-\ell_j)/a_j\) decreases strictly. Each of the three counts \(J_j(n)\) increases strictly in this range.
\end{lem}
\begin{proof}
Here \(t\le1/250\). Write \(G=G_j\) and \(k=k_j\) locally. Multiplying the first difference of the rescaled ratio by \(E(n)E(n+1)/K^2>0\) gives, up to the errors of Lemma~\ref{lem:contour},
\[
 \mathcal D=I_1(G)I_0(1)-I_0(G)I_1(1).
\]
With \(z=t\e^{\ii\theta}\), \(w=t\e^{\ii\phi}\), interchange \(\theta,\phi\) and average. Against \(\dd\omega(\theta)\dd\omega(\phi)\) the integrand becomes
\begin{equation}\label{eq:det}
 \tfrac12\e^{-\ii(\theta+\phi)/2}F(z)F(w)
             (\e^z-\e^w)(G(z)-G(w)).
\end{equation}
For a function \(f\) use \([f]=(f(z)-f(w))/(z-w)\) with the derivative on the diagonal. On the chord \(|b_j-1|\le15t\), \(|F-1|\le t\). Integrating derivatives along it gives
\begin{equation}\label{eq:divided}
 \abs{[G]-[z^k]}\le15(k+1)t^k,\qquad
 \abs{F(z)F(w)[\e^z]-1}\le(1+t)^2\e^t-1<0.014 .
\end{equation}
Indeed, differentiate \(z^k(b_j-1)\) for the first inequality and use \(|[\e^z]-1|\le\e^t-1\) for the second.

Now \((z-w)^2=-\e^{\ii(\theta+\phi)}|z-w|^2\). The real part of \(\e^{\ii(\theta+\phi)/2}[z^k]/t^{k-1}\) is
\[
 \begin{cases}
  \cos((\theta+\phi)/2),&k=1,\\
  2\cos((\theta-\phi)/2)\cos(\theta+\phi),&k=2 .
 \end{cases}
\]
Both are at least \(\sqrt3/2\) throughout the square of integration. Restoring \(F(z)F(w)[\e^z]\) and replacing \([z^k]\) by \([G]\) changes the normalised factor by at most \(1.014\cdot45t+2\cdot0.014<0.22\). Thus the real part of \eqref{eq:det} is at most \(-t^{k-1}|z-w|^2/4\) everywhere.

Restrict now to \(h/2\le\theta\le h\), \(-h\le\phi\le-h/2\). On this rectangle \(|z-w|\ge2t\sin(h/2)\ge0.9th\). Its product mass is at least \(\e^{-2}/(4\pi)\), since \(2(1-\cos\theta)\le\theta^2\). The integrals are real by conjugation, so
\begin{equation}\label{eq:margin}
 \mathcal D\le-\frac{0.81\e^{-2}}{16\pi C}t^{k+2}<-0.001t^{k+2}.
\end{equation}
Each integral has modulus below 3 by the mass bound, \(|G|\le1\) and \(|F\e^{mz}|\le(1+t)\e^t\). Restoring the four coefficient errors costs at most \(12t^7+2t^{14}<14t^7<0.001t^{k+2}\), including \(k=2\).

For the counts themselves, \(\Delta J_j(n)\) divided by \(K\) has integrand \(\e^{-\ii\theta/2}F(z)H_j(z)(\e^z-1)\) for \(j=0,1,2\). Here \(|H_j/\ell_j-1|\le0.1t(1+15t)\). After division by \(\ell_jt\) the integrand differs from \(\e^{\ii\theta/2}\) by at most
\[
 (1+t)(1+0.1t(1+15t))\e^t-1<0.02,
\]
using \((\e^z-1)/z=\int_0^1\e^{uz}\dd u\). Its real part exceeds \(0.6\). The subarc \(|\theta|\le h\) has mass at least \(2/(\e\sqrt\pi)\), so the rescaled integral exceeds \(1.2/(\e\sqrt\pi)>0.249\). By linearity in Lemma~\ref{lem:contour}, the error on this scale is at most \(2(\ell_j+|a_j|)t^7/(\ell_jt)\le2.2t^6\).
\end{proof}

\subsection{Closing the finite interval}

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{cor:raw}]
A strictly decreasing sequence with limit zero is positive. Applying this to the centred ratios in Lemma~\ref{lem:sign}, with Corollary~\ref{cor:orders}, proves both strict signs on the infinite tail. The cutoff is \(\lceil62500C+1/24\rceil=102809\).

For the finite check, start with \(p(0)=1\) and compute the values through \(n=120000\) by Euler's pentagonal recurrence \cite[(27.14.6)]{dlmf},
\[
 p(n)=\sum_{k\ge1}(-1)^{k-1}
 \bigl(p(n-k(3k-1)/2)+p(n-k(3k+1)/2)\bigr).
\]
For \(J_j\) multiply the resulting series by \(N_j(1-q)^2\) from \eqref{eq:numer}, then divide successively by \(F_3,F_4,F_5,F_6\). Each division by \(F_i\) replaces \(v_n\) by \(v_n+v_{n-i}\) for increasing \(n\ge i\). For \(E\) shift \(p\) by two and divide by \(F_1,F_2\). Check \(E=J_0+J_1+J_2\) throughout.

For \(X=J_0,J_1,J_2,U\) take \(\sigma=1,-1,1,1\), respectively. The two inequalities below detect failures of the side and step conditions in Table~\ref{tab:main}. Test the first for \(2\le n\le120000\) and the second for \(2\le n\le119999\).
\begin{equation}\label{eq:tests}
 \sigma(18X(n)-18\ell_j E(n))\ge0,\qquad
 \sigma\bigl(X(n+1)E(n)-X(n)E(n+1)\bigr)\le0 .
\end{equation}
These exact tests give Table~\ref{tab:fail}. Equality occurs only for \(\rho_0\) at 7 in the first test and \(\rho_2\) at \(2,3,4\) in the second.

\begin{table}[htbp]\centering
\caption{All failures of the eventual strict signs, including ties. Ranges of a given parity include their endpoints.}\label{tab:fail}
\smallskip\small
\begin{tabular}{@{}lll@{}}
\toprule
& Side failures & Step failures\\\midrule
\(\rho_0\)& \(2,5,7,9,15\)& \(2\) and odd \(5\) to \(73\)\\
\(\rho_1\)& \(2,5\)& \(2,5,6,7,10,12,13,15,18,21,24,25,27,30,31,33,39\)\\
\(\rho_2\)& \(6,10,12\)& \(3\) and even \(2\) to \(86\)\\
\(Q\)& \(3\) and even \(4\) to \(30\)& \(3\) and even \(4\) to \(122\)\\
\bottomrule
\end{tabular}
\end{table}

For \(n\ge2\) the corresponding lists for \(\Delta J_j\le0\) are \((2,5)\), \((4)\), and \((2,3,4,6,8,10,12)\). The lists for \(J_0\le J_1\) and \(J_1\le J_2\) are \((3,4,6,7,8,14)\) and \((2)\). The inequality \(J_0>J_1\) persists on the tail since \(\rho_0\) increases and \(\rho_1\) decreases. The inequality \(J_1>J_2\) follows there from \(\rho_1>4/9>1/18>\rho_2\). The overlap of the two ranges and the last entry in each failure list prove the assertions, including minimality.
\end{proof}
\newpage
\section{The last reversals}\label{sec:roots}

Why do the first differences in Table~\ref{tab:fail} keep changing sign long after the ratios have settled on one side of their limits? Taking a first difference reduces the smooth term by two powers of \(t\) by \eqref{eq:drift}. An alternating term changes sign at every step and suffers no such loss. Figure~\ref{fig:steps} shows how close the odd steps of \(\rho_0\) come to zero while the even steps are still comparatively large.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{scope}[x=3.45mm,y=.159mm]
\foreach \v in {0,50,100,150}{
 \draw[black!18] (-.45,\v)--(20.45,\v);
 \node[left] at (-.5,\v){\(\v\)};}
\draw[navy] (-.45,0)--(20.45,0);
\foreach \n/\v in {64/151.595210,65/-20.049632,66/129.467015,67/-20.178744,68/127.856228,69/-15.596144,70/108.073324,71/-0.143954,72/94.925443,73/-0.200895,74/92.694126,75/1.977659,76/80.623475,77/10.669991,78/72.089773,79/10.520425,80/69.846448,81/11.612656,82/62.184699,83/16.308492,84/56.637515}{
 \ifodd\n\def\clr{rust}\else\def\clr{navy}\fi
 \draw[\clr,line width=.65pt] (\n-64,0)--(\n-64,\v);
 \fill[\clr] (\n-64,\v) circle (1.38pt);}
\foreach \n in {64,68,72,76,80,84} \node at (\n-64,-47){\(\n\)};
\node at (10,184){\(10^6\Delta\rho_0(n)\)};
\end{scope}
\begin{scope}[shift={(9.8cm,0)},x=11mm,y=11.6mm]
\foreach \v in {0,1,2}{
 \draw[black!18] (-.45,\v)--(2.45,\v);
 \node[left] at (-.46,\v){\(\v\)};}
\draw[navy] (-.45,0)--(2.45,0);
\foreach \x/\n/\v in {0/71/-0.143954,1/73/-0.200895,2/75/1.977659}{
 \draw[rust,thick] (\x,0)--(\x,\v);
 \fill[rust] (\x,\v) circle (1.65pt);
 \node at (\x,-.644){\(\n\)};}
\node at (1,2.52){Odd steps near \(73\)};
\end{scope}
\end{tikzpicture}
\caption{Steps of the preservation probability, indexed by \(n\). The right panel shows three odd steps on an enlarged scale, also in millionths. The last two negative steps are both smaller than \(0.21\) in absolute value.}\label{fig:steps}
\end{figure}

\subsection{Ratios of sums over roots}

Grouping the arcs by the order of the root of unity lets us estimate the error after three groups and compare the approximations at the four final reversals.

Use \(t,K\) from \eqref{eq:params} and put \(c_n(R)=[q^n]PR/K\). For a reduced fraction \(a/b\) modulo one write
\[
 \zeta=\e^{2\pi\ii a/b},\qquad D_b=C/(bt),\qquad z=(t/b)\e^{\ii\theta}.
\]
Set \(((x))=\{x\}-1/2\) off the integers and zero at integers. The Dedekind sum
\[
 s(a,b)=\sum_{v=1}^{b-1}((v/b))((av/b))
\]
has values \(0,0,1/18,-1/18,1/8,-1/8\) at the respective fractions \(0/1\), \(1/2\), \(1/3\), \(2/3\), \(1/4\) and \(3/4\). For \(0<\gamma<\pi/2\) set
\begin{equation}\label{eq:arcs}
\begin{aligned}
 A_{a,b}(R;\gamma)&=\sqrt{D_b/\pi}\int_{-\gamma}^{\gamma}
  \e^{2D_b(\cos\theta-1)-\ii\theta/2}\,2z^2R(\zeta\e^{-z})\dd\theta,\\
 S_m(R;\gamma)&=\sum_{b\le m}\ \sum_{a\bmod b}^{*}
 b^{3/2}\e^{-2C(1-1/b)/t}\e^{\pi\ii s(a,b)-2\pi\ii na/b}
 A_{a,b}(R;\gamma).
\end{aligned}
\end{equation}
The star denotes reduced residues, including \(0/1\). Formula~\eqref{eq:arcs} includes the factor from \(\mathrm dz=\ii z\dd\theta\) (Appendix~\ref{app:arcs}). Each \(b\) gives one group of arcs, with conjugate terms paired. For nonzero denominators set
\begin{equation}\label{eq:ratios}
 \gamma=\arccos(1/4),\qquad r_{j,m}(n)=\frac{S_m(R_j;\gamma)}{S_m(R_E;\gamma)} .
\end{equation}
Both \(t\) and the phase depend on \(n\). We sum the groups separately in numerator and denominator, divide, then take the first difference. For each fixed \(m\ge1\) the denominator tends to one as \(n\to\infty\) by the Gaussian calculation in Proposition~\ref{pr:smooth}.

\begin{prop}[The first periodic terms]\label{pr:periods}
Let \(\vect r_m=(r_{0,m},r_{1,m},r_{2,m})\) and put
\begin{equation}\label{eq:vectors}
 \alpha=(-3,4,-1)/180,\quad\beta=(-1,0,1)/2,\quad
 \chi=(2/3,-8/9,2/9)=-40\alpha .
\end{equation}
Then \(\vect r_1\) has linear correction \(\alpha t\) and
\begin{equation}\label{eq:periods}
\begin{aligned}
 \vect r_2-\vect r_1&=(-1)^n2^{3/2}\e^{-C/t}\bigl(\beta+O(t)\bigr),\\
 \vect r_3-\vect r_2&=2\cdot3^{3/2}\e^{-4C/(3t)}
 \bigl(\chi\cos(\pi/18-2\pi n/3)+O(t)\bigr).
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
For fixed \(b\) the argument of \eqref{eq:transfer} applies to \(2z^2R(\zeta\e^{-z})\), analytic at zero by \eqref{eq:rational}. The change of variable \(y=2\sqrt{D_b}\sin(\theta/2)\) gives the same Gaussian integral for the amplitudes \(1\) and \(z/(t/b)\), since the real part after multiplication by \(\e^{-\ii\theta/2}\) is \(\cos(\theta/2)\) in both cases. Thus the constant and linear monomials give \(1\) and \(t/b\), respectively, up to exponentially small errors. For \(b=1\) this gives the stated linear correction.

At \(-\e^{-z}\), \(L_v\) has leading term \(1/(vz)\) for even \(v\) and is bounded for odd \(v\). In \(R_Q\) the numerator tends to 8 and \(F_2F_4\sim8z^2\). Thus the constant terms of \(2z^2(R_E,R_2,R_Q)\) are \((0,1/2,2)\). At a primitive cube root the corresponding triple is \((0,2/9,0)\), since only \(L_3^2\) gives a double pole in \(R_2\), and \eqref{eq:cancel} applies. Formula~\eqref{eq:vector} gives \(\beta,\chi\).

Write \(B_m(R)=S_m(R;\gamma)-S_{m-1}(R;\gamma)\). For \(m=2,3\),
\[
 r_{j,m}-r_{j,m-1}=
 \frac{B_m(R_j)-r_{j,m-1}B_m(R_E)}{S_m(R_E;\gamma)} .
\]
Here \(r_{j,m-1}=O(1)\), the denominator is \(1+O(t)\) and the amplitude of \(B_m(R_E)\) has zero constant term. In \eqref{eq:arcs} the phase at \(1/2\) is \((-1)^n\), and the conjugate phases at \(1/3,2/3\) sum to \(2\cos(\pi/18-2\pi n/3)\). This proves \eqref{eq:periods}.
\end{proof}

The proportionality in \eqref{eq:vectors} has a local origin. By \eqref{eq:cancel}--\eqref{eq:vector} both corrections come from \(R_2\) alone. At \(q=\e^{-z}\), expansion of \(L_v=1/(vz)-1/2+O(z)\) gives \(R_2=1/(36z^2)-1/(60z)+O(1)\) and \(R_E=1/(2z^2)-1/(4z)+O(1)\). The linear coefficient of \(R_2/R_E\) is \(-1/180\). The double pole at a cube root therefore gives the factor \((2/9)/(-1/180)=-40\).

\subsection{What remains after three groups}

\begin{thm}\label{th:res}
With the cutoff in \eqref{eq:ratios}, let
\[
 X_*=\e^{-3C/(2t)},\qquad \psi_n=\pi/8-\pi n/2,\qquad
 c=(-1/2,1,-1/2,-1)
\]
in the order \(0,1,2,Q\). For each of these indices the residual \(e_j(n)=\rho_j(n)-r_{j,3}(n)\) satisfies
\begin{equation}\label{eq:res}
\begin{aligned}
 e_j(n)&=4c_jtX_*\cos\psi_n+O(t^2X_*),\\
 \Delta e_j(n)&=4c_jtX_*\Re\bigl((-\ii-1)\e^{\ii\psi_n}\bigr)+O(t^2X_*).
\end{aligned}
\end{equation}
For both \(f=e_j\) and \(f=\Delta e_j\) we have \(\lim_{n\to\infty}-(t/C)\log|f(n)|=3/2\).
\end{thm}
\newpage
\begin{proof}
Lemma~\ref{lem:four} in Appendix~\ref{app:arcs} gives the four groups with the wider angle \(\gamma'=\arccos(1/5)\) and an error \(O(\e^{-1.55C/t})\). On the ends \(\gamma\le|\theta|\le\gamma'\) the two real exponentials in \eqref{eq:arcs} combine to give
\[
 \e^{-2C(1-1/b)/t}\e^{2D_b(\cos\theta-1)}
 =\exp\!\left[-\left(2-\frac{2\cos\theta}{b}\right)\frac Ct\right].
\]
Shortening group \(b\) to \(\gamma\) therefore costs
\(O(\sqrt t\,\exp(-(2-1/(2b))C/t))\).
Indeed \(2z^2R\) is bounded, the normalising factor is \(O(t^{-1/2})\), and \(\sin\theta\) is bounded away from zero in modulus on the ends, giving an integration factor \(O(t)\). For \(b\ge2\) this is \(o(t^2X_*)\). The case \(b=1\) requires a cancellation.

Centre at the exact ratio \(r=r_{j,3}(n)\) for this \(n\). We have \(S_3(R_j-rR_E;\gamma)=0\) and
\begin{equation}\label{eq:centre}
 e_j(n)=\frac{c_n(R_j-rR_E)}{c_n(R_E)},\qquad c_n(R_E)=1+O(t).
\end{equation}
The estimates for the two fixed kernels combine uniformly because \(r\) is bounded. From \eqref{eq:transfer} and the exponentially small higher groups,
\(r=\ell_j+\lambda_jt+O(t^2)\), where \(\lambda_j=a_j\) for \(j=0,1,2\) and \(\lambda_Q=0\). On the first pair of ends write \(u=\e^{\ii\theta}\). After removing the real exponential weight, the centred integrand is
\[
 u^{-1/2}F(tu)(H_j(tu)-r)
   =\lambda_j t\,u^{-1/2}(u-1)+O(t^2).
\]
The two ends are conjugate since \(r\) is real, and \(u^{-1/2}(u-1)=2\ii\sin(\theta/2)\) is purely imaginary pointwise. Their combined contribution is therefore \(O(t^2\sqrt t\,X_*)=o(t^2X_*)\). An estimate on each uncentred kernel separately would miss this cancellation.

At \(\zeta=\ii\), \(R_E\) is regular and \(R_2,R_Q\) have simple poles. After the poles are cancelled, \(F_4R_2\) and \(F_4R_Q\) take the values \(-1,-2\). Since \(F_4\sim4z\), \eqref{eq:vector} gives
\[
 2z^2 R_j(\ii\e^{-z})=c_jz+O(z^2),\qquad
 c_j=\tfrac12\left.(1-q^4)R_j(q)\right|_{q=\ii}.
\]
The subtracted term \(2rz^2R_E(\ii\e^{-z})\) is uniformly \(O(z^2)\). The linear term integrates to \(c_jt/4\) up to exponentially small error. With \(4^{3/2}=8\) and \(s(1,4)=1/8\), the arc at \(\ii\) contributes \(2c_jtX_*\e^{\ii\psi_n}+O(t^2X_*)\). Adding its conjugate and using \eqref{eq:centre} proves the first line of \eqref{eq:res}.

At the next index \(t\) changes by a factor \((1+t^2/C)^{-1/2}\), \(X_*\) by \(1+O(t)\) and \(\e^{\ii\psi_n}\) by \(-\ii\). This gives the second line. With \(A=\cos(\pi/8)>B=\sin(\pi/8)>0\) the four cosines are \(A,B,-A,-B\). Neither these values nor their cyclic differences vanish. Taking logarithms proves both limits.
\end{proof}

Call a nonconstant linear combination of the three jump probabilities a \emph{contrast}. Up to a nonzero scale factor and an additive constant, exactly one contrast cancels the leading amplitude at each order. At \(-1\) it is \(\rho_1\), at the primitive cube roots it is \(Q\), and at the primitive fourth roots it is \(\rho_0-\rho_2\). Indeed the three amplitude vectors \(\beta,\chi,(c_0,c_1,c_2)\) are nonzero with coordinate sum zero. Their orthogonal planes each contain \((1,1,1)\) and the stated independent direction. Cancelling a leading amplitude need not remove a whole group.

\newpage
\subsection{Four finite comparisons}

\begin{prop}\label{pr:finite}
Table~\ref{tab:reversals} gives the first differences at the last reversal of each statistic, rounded to four decimal places after multiplication by \(10^6\).
\end{prop}
\begin{table}[htbp]\centering
\caption{Successive approximations \(10^6\Delta r_{j,m}(n)\) and the exact step \(10^6\Delta\rho_j(n)\) rounded for comparison.}\label{tab:reversals}
\smallskip\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& \(n\) & \(m=1\) & \(m=2\) & \(m=3\) & \(m=4\) & Exact\\\midrule
\(\rho_0\)&73 &\(47.0270\)&\(0.4342\)&\(-0.2235\)&\(-0.2006\)&\(-0.2009\)\\
\(\rho_1\)&39 &\(-217.8330\)&\(-152.8678\)&\(52.1515\)&\(57.5054\)&\(35.5698\)\\
\(\rho_2\)&86 &\(16.7856\)&\(-0.8056\)&\(-0.3316\)&\(-0.3355\)&\(-0.3351\)\\
\(Q\)&122 &\(7.3513\)&\(-0.0828\)&\(-0.0708\)&\(-0.0709\)&\(-0.0709\)\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For the last column, divide the cross-products in \eqref{eq:tests} by \(E(n)E(n+1)\), omitting \(\sigma\). For \(m=1,\ldots,4\), the interval calculation in Appendix~\ref{app:arcs} places each scaled value strictly within \(0.00005\) of the displayed decimal.
\end{proof}

For \(\rho_2\) at 86 and \(Q\) at 122, including the arc at \(-1\) reverses the sign predicted by the arc at \(1\). For \(\rho_1\) at 39 the cube roots are needed. The fourth group preserves all four correct signs, yet at 39 it increases the absolute error. These are statements about the specified approximations at fixed indices.

The first row explains the sign in \eqref{eq:tiny}. Adding the arc at \(-1\) reduces the predicted increase in the probability of preservation from \(47.0270\) to \(0.4342\) millionths. The cube roots turn it into a decrease, hence an increase in the probability of change. That this is the \emph{last} increase follows from the determinant and the exact integer tests in Section~\ref{sec:thresholds}.

\appendix
\section{Explicit bounds for the common contour}\label{app:explicit}

We prove Lemma~\ref{lem:contour}. The general transfer of asymptotic expansions by Wright's circle method is discussed, for example, in \cite[Proposition 4.4]{bcmo}. Here we need uniform numerical bounds for two coefficients with the same normalisation.

\subsection*{Local factors}

For \(|z|\le0.006\) put \(X=1-\e^{-z}\), so \(|X|\le r=0.0061\). Define polynomials
\begin{equation}\label{eq:poly}
 Y=\left.\frac D{F_1F_2}\right|_{q=1-X},\qquad
 V_j=\frac{\left.(N_j/q^2)\right|_{q=1-X}-\ell_jY}{a_j X^{k_j}} .
\end{equation}
All five constant terms equal 180. In particular, \(Y=(1+q+q^2)(1+q^2)(1+q+\cdots+q^4)(1+q+\cdots+q^5)\) at \(q=1-X\). Expand \eqref{eq:numer} using \([X^s](1-X)^v=(-1)^s\binom vs\). For \(B(X)=\sum B_iX^i\) this gives the rational bounds in Table~\ref{tab:bounds}.

\begin{table}[t]\centering
\caption{Strict upper bounds on the disc of radius \(61/10000\).}\label{tab:bounds}
\smallskip\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(B\)& \(Y\)&\(V_0\)&\(V_1\)&\(V_2\)&\(V_Q\)\\\midrule
\(\sum_{i>0}|B_i|r^i\)&7.281&0.475&1.412&4.225&4.456\\
\(\sum_{i>0}i|B_i|r^{i-1}\)&1218&96&254&726&741\\\bottomrule
\end{tabular}
\end{table}

In particular, \(|Y|\ge180-7.281>172\) and \(|V_j|\le180+4.456<185\). Thus \(|V_j/Y|\le185/172\) and its \(X\)-derivative is bounded by \(750/172+185\cdot1220/172^2<12.1\). The integral \(X/z=\int_0^1\e^{-uz}\dd u\) gives \(|X/z|<1.007\) and \(|(X/z)^\prime|<0.504\). Also \(|X'|\le1.007\). The identity \(b_j=(X/z)^{k_j}V_j/Y\) gives
\[
 |b'_j|\le 2\cdot1.007\cdot0.504\cdot185/172+1.007^3\cdot12.1<15 .
\]
For \(F(z)=\e^{-z/2}/(\shc(z/2)\shc(z))\), where \(\shc(v)=\sinh(v)/v\) with value 1 at zero, each hyperbolic factor differs from 1 by less than \(10^{-5}\) and has derivative below \(0.003\) in modulus. These bounds follow by summing the absolute series \(\sum_{j\ge1}0.006^{2j}/(2j+1)!\) and its derivative at \(0.006\). Hence \(|F'|\le1\).

\subsection*{Outer segment}

In Cauchy's formula use \(q=\e^{-z}\), \(\Re z=t\), \(|\Im z|\le\pi\), with measure \(\mathrm dz/(2\pi\ii)\) upwards and coefficient weight \(\e^{(n+m)z}\). For \(t\le|\Im z|\le\pi\) the first term in \(\log P(q)=\sum_{j\ge1}q^j/(j(1-q^j))\) gives
\begin{equation}\label{eq:outer}
 \log\frac{P(\e^{-t})}{|P(q)|}
 \ge\frac{\sinh t}{2}\frac{1-\cos t}{(\cosh t-1)(\cosh t-\cos t)}
 \ge 0.48/t .
\end{equation}
Indeed, for the first term the loss is increasing in \(1-\cos(\Im z)\) and the other losses are nonnegative. Use \(0.499t^2\le1-\cos t\le t^2/2\) and \(\cosh t-1\le0.501t^2\). Also \(\log P(\e^{-t})\le C/t\) by \(1/(\e^{jt}-1)\le1/(jt)\).

Here \(|F_v|\ge vt/(1+vt)\) for every positive integer \(v\). Thus \(|R_E|\le2t^{-2}\) and \(|R|\le10^6t^{-4}\) for all kernels in the lemma. Indeed \(\prod_{v=3}^6((1+vt)/v)<1\), \(|1-q|\le2\) and \(180(4\|N_j\|_1+2)<10^6\), where the norm sums the absolute coefficients, including for \(N_Q\). The outer contribution after division by \(K\) is at most \(4\pi\sqrt{2C}\,\e^{2t}10^6t^{-4}\e^{-0.48/t}\), using \(m+1/24<2\).

\subsection*{Deformation and truncation}

On \(|\Im z|\le t\), the eta transformation \cite[(23.18.5)--(23.18.6)]{dlmf} gives, with principal square root,
\begin{equation}\label{eq:eta1}
 P(\e^{-z})=\sqrt{z/(2\pi)}\,\e^{C/z-z/24}P(\e^{-4\pi^2/z}).
\end{equation}
Here \(\Re(1/z)\ge1/(2t)\). The last product differs from one by at most \(4\e^{-2\pi^2/t}\), since \(|\log P(v)|\le|v|/(1-|v|)^2\). Put \(w=z/t\). After removing that product the normalised integral has measure \(\mathrm dw/(\ii h\sqrt\pi)\) and integrand
\[
 \exp((w+w^{-1}-2)/h^2)\,w^{-3/2}F(tw)G(tw)\e^{mtw}.
\]
Deform the segment from \(1-\ii\) to \(1+\ii\) onto the unit arc between angles \(\pm\pi/4\) and the two radial joins. The region lies in the right half-plane. The joins have \(\Re(w+w^{-1})\le3/2\). On the part of the arc where \(|\theta|\ge\pi/6\) the saving is at least \((2-\sqrt3)C/t>0.43/t\). On all three paths \(1\le|w|\le\sqrt2\), so \(|tw|<0.006\) and the amplitude has modulus below 3 by the local bounds. The segment, joins and discarded arc have lengths \(2\), \(2(\sqrt2-1)\) and \(\pi/6\), respectively. Thus the product error, joins and truncation together cost at most \(100h^{-1}\e^{-0.43/t}\).

The total is at most \(10^9t^{-6}\e^{-0.43/t}<t^7\). At the endpoint \(10^9\,250^{13}\e^{-107.5}<3.07\cdot10^{-7}\), and \(y^{13}\e^{-0.43y}\) decreases for \(y\ge250\). On the retained arc \(\mathrm dw=\ii w\dd\theta\), giving \eqref{eq:integral} and completing the proof.

\section{Root-of-unity arcs and finite enclosures}\label{app:arcs}

\begin{lem}\label{lem:four}
Let \(\gamma'=\arccos(1/5)\). For \(R=R_E,R_0,R_1,R_2,R_Q\) and any \(\epsilon>0\),
\begin{equation}\label{eq:four}
 c_n(R)=S_4(R;\gamma')+O_\epsilon\bigl(\exp(-(8/5-\epsilon)C/t)\bigr).
\end{equation}
\end{lem}
\begin{proof}
Put \(x=1/5\) and use the circle \(|q|=\e^{-xt}\). Keep intervals of angular radius \(2t\) about each root of order at most four, disjoint for small \(t\). Taking the supremum over the complementary arcs, we claim that
\begin{equation}\label{eq:far}
 \limsup_{t\to0}\ \sup t\log|P(q)|\le xC .
\end{equation}
Suppose a sequence of remaining angles violates \eqref{eq:far} by a fixed positive amount. Pass to a subsequence with angles \(\phi\to\phi_0\) modulo \(2\pi\). For \(q=\e^{-xt+\ii\phi}\),
\[
 t\log P(q)=\sum_{j\ge1}\frac{t}{j(\e^{j(xt-\ii\phi)}-1)},\qquad
 \left|\frac{t}{j(\e^{j(xt-\ii\phi)}-1)}\right|\le\frac{1}{xj^2}.
\]
If \(\phi_0/(2\pi)\) is irrational, each term tends to zero. For a rational limit with reduced denominator \(d\), only multiples of \(d\) can contribute. Take a further subsequence on which the signed angular displacement \((\phi-\phi_0)/t\) converges in the extended real line to \(v\). For fixed \(j\) divisible by \(d\) the summand is asymptotic to \(t/(j^2(xt-\ii(\phi-\phi_0)))\). By dominated convergence the limiting real part of the sum is
\[
 \frac{xC}{d^2(x^2+v^2)}
\]
with value zero for infinite \(v\). For \(d\ge5\) this is at most \(C/(xd^2)\le xC\). For \(d\le4\) the excluded intervals give \(|v|\ge2\), so the bound is \(xC/(x^2+4)<xC\). This contradicts the assumed violation in every case. The coefficient weight adds \(xC/t+O(t)\) to the logarithm. The rational factors grow at most polynomially in \(t^{-1}\) by \eqref{eq:rational} and \eqref{eq:numer}.

On a retained piece set \(q=\zeta\e^{-z}\), \(\Re z=xt\), \(|\Im z|\le2t\). Choose \(a'\) with \(aa'\equiv-1\bmod b\). The matrix
\[
 \begin{pmatrix}a'&-(aa'+1)/b\\ b&-a\end{pmatrix}
 \quad\text{takes}\quad \tau=a/b+\ii z/(2\pi)
 \quad\text{to}\quad a'/b+2\pi\ii/(b^2z).
\]
With \(\eta(\tau)=\e^{\pi\ii\tau/12}/P(q)\), the eta multiplier apart from the square root is \(\exp(\pi\ii((a'-a)/(12b)+s(a,b)))\) by \cite[(23.18.5)--(23.18.7)]{dlmf}. Restoring \(P\) cancels the phase involving \(a'-a\), so
\begin{equation}\label{eq:eta}
 P(q)=\e^{\pi\ii s(a,b)}\sqrt{\frac{bz}{2\pi}}\,
 \e^{C/(b^2z)-z/24}P\left(\e^{2\pi\ii a'/b-4\pi^2/(b^2z)}\right).
\end{equation}
The square root is principal. We replace the last product by one on the original vertical segment, before deforming the contour. Since \(\Re(1/z)\ge x/((x^2+4)t)\) there, the relative error is \(O(\exp(-4\pi^2\Re(1/z)/b^2))\). As \(4\pi^2>C\), the absolute error before normalisation is at most \(\e^{xC/t}\) times a power of \(t^{-1}\).

In the variable \(w=z/t\) join \(x\pm2\ii\) horizontally to \(x/b\pm2\ii\) and then vertically to \(b^{-1}\e^{\pm\ii\gamma'}\). The deformation stays in \(\Re w>0\), where the integrand is analytic. For \(w=u\pm2\ii\) on a horizontal join, \(x/b\le u\le x\), so
\[
 \Re\!\left(w+\frac{1}{b^2w}\right)=u+\frac{u}{b^2(u^2+4)}\le\frac{5x}{4}.
\]
On a vertical join \(\Re w=x/b\) and \(|w|\ge1/b\) give the bound \(2x/b\). In Cauchy's integral the weight is \(\zeta^{-n}\e^{nz}\) and the \(z\)-path runs upwards. On the arc use \(\mathrm dz=\ii z\dd\theta\) and \((n-1/24)z+C/(b^2z)=2D_b\cos\theta\). After factoring out \(2z^2R\) and normalising, the algebraic prefactor is
\[
 \frac{4\pi\sqrt{2C}}{4\pi z}\sqrt{\frac{bz}{2\pi}}
   = b^{3/2}\sqrt{D_b/\pi}\,\e^{-\ii\theta/2},
\]
giving \eqref{eq:arcs} with the exponential and Dedekind phase. All discarded contributions have unnormalised exponential rate at most \(2x\) in units of \(C/t\). Division by \(K\) gives decay rate \(2-2x=8/5\) up to the \(\epsilon\) allowance in \eqref{eq:four}, which also absorbs polynomial factors.
\end{proof}

\subsection*{A finite certificate for Table~\ref{tab:reversals}}

Here we integrate \eqref{eq:arcs} directly at \(\gamma=\arccos(1/4)\). No constant from Lemma~\ref{lem:four} is needed. For each \(L\in\{73,39,86,122\}\) we use the seven areas \(L-2,\ldots,L+4\). They lie between 37 and 126, so \(0.11<t<0.22\) and \(D_b<15\). Apply the 26-point Gauss--Legendre rule on each of 64 equal panels of \([-\gamma,\gamma]\). Take the roots \(\xi\) of the standard Legendre polynomial \(P_{26}^{\rm Leg}\), weights \(2/((1-\xi^2)((P_{26}^{\rm Leg})'(\xi))^2)\) and the affine change of variables to each panel \cite[Section 3.5(v)]{dlmf}.

On the complex disc of radius \(1/8\) about any panel centre, \(|\Re\theta|<1.45\), \(|\Im\theta|\le1/8\). Thus \(\Re z>(0.11/4)\e^{-1/8}\cos(1.45)>0.0027\), \(|z|<0.25\) and \(|1-q^j|>0.002\) for \(q=\zeta\e^{-z}\), \(j\ge1\). The exponential inside the integral has modulus at most \(\exp(30(\cosh(1/8)-1)+1/16)<2\). For \(R_E\) use its two denominator factors. For \(j=0,1,2,Q\), \eqref{eq:numer} gives
\[
 R_j=\frac{(1-q)^2N_j}{F_3F_4F_5F_6},\qquad
 \bigl(\|(1-q)^2N_j\|_1\bigr)_{j=0,1,2,Q}=(44,56,24,100).
\]
Since \(2|z|^2<1/8\), the integrand in \(A_{a,b}\) is analytic on each disc and bounded there by \(2\cdot100\cdot500^4/8<10^{15}\).

The panel half-length \(\gamma/64\) is less than one sixth of the disc radius. Cauchy's bound on the Taylor tail after degree 51 is \(10^{15}6^{-52}/(1-1/6)\). The quadrature is exact to degree 51, and the positive weights sum to the panel length after rescaling. Bounding both the integrated tail and its quadrature gives an absolute error in \(A_{a,b}\) below
\begin{equation}\label{eq:gauss}
 2(2\gamma)\sqrt{D_b/\pi}\,10^{15}\frac{6^{-52}}{1-1/6}<10^{-23}.
\end{equation}
Evaluate the finite sums with 168-bit Arb balls \cite{arb}, enlarging each real and imaginary component by \(10^{-23}\) before applying the outer factors. One can integrate just \(R_E,R_2,R_Q\) and recover the other two by linearity. For \(b=3,4\) take twice the real part of the phased contribution for \(a=1\). All \(28\cdot4=112\) partial denominators exceed \(0.89\). Subtract consecutive ratios, multiply by \(10^6\) and check containment in the open rounding intervals of radius \(0.00005\). The closest approach to a rounding boundary is at \(n=86,m=3\), with a margin greater than \(4.45\cdot10^{-7}\) in the scaled units of Table~\ref{tab:reversals}.

\clearpage
\section*{Reproducibility}
\addcontentsline{toc}{section}{Reproducibility}

The checks run offline after installation. The tested versions were CPython 3.12.16, SymPy 1.14.0 and python-flint 0.9.0 (FLINT 3.6.0). Run \texttt{python anc/run\_checks.py} for all checks or add \texttt{-{}-integers} for the threshold check alone. The latter uses only the standard library. For each \(n=1,\ldots,120000\), write \(n,E,J_0,J_1,J_2\) in that order, one integer per line, in lower-case Python \texttt{hex} format with prefix \texttt{0x} and a line feed after every value. The SHA-256 digest of the 600\,000 ASCII lines is
\begin{center}\small
\texttt{ce163eb4776f309badd70992fcc841d5262ad1e2899991f1635ba37a4a4a7007}.
\end{center}
\noindent The direct check of the bijection covers \(n\le30\). A second extraction uses addable cells and Jacobi's identity for \(P^{-3}\). For Table~\ref{tab:reversals}, \texttt{gauss.py} reads the integer cross-products, verifies the nodes and weights, and records the enclosures in \texttt{rounding.csv} and \texttt{denominators.csv} under \texttt{anc/results/}.

\end{document}